\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[hmargin=26mm,vmargin=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{154861}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\usepackage{bookmark}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\Hs}{\mathcal H}
\newcommand{\PP}{\mathcal P}
\newcommand{\CC}{\mathcal C}
\newcommand{\LL}{\mathcal L}
\newcommand{\dimH}{\dim_{\mathrm H}}
\newcommand{\dimP}{\dim_{\mathrm P}}
\newcommand{\dl}{\underline{\dim}_{\mathrm B}}
\newcommand{\du}{\overline{\dim}_{\mathrm B}}
\newcommand{\di}{\underline{\dim}_{\theta}}
\newcommand{\da}{\overline{\dim}_{\theta}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\ssK}{\mathfrak s}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ent}{\mathsf H}
\newcommand{\trr}{\mathcal T}
\newcommand{\wire}{\mathsf E}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\rr}{\mathord\preceq}
\newcommand{\zz}{\preceq_{\Z}}
\newcommand{\cube}{\mathcal U}

\newcommand{\e}{\mathrm e}

\numberwithin{equation}{section}
\hypersetup{pdfauthor={Axel Hu (sponsor), OpenAI Codex (research, writing and formalization)},pdftitle={Prefix tensors and dimensions of sub-self-similar sets}}
\title{\vspace{-9mm}Prefix tensors and dimensions of\\sub-self-similar sets}
\author{\normalsize Sponsored by \textbf{Axel Hu}\\[1pt]
\small Research, writing and Lean formalization by OpenAI Codex}
\date{}
\begin{document}
\maketitle
\vspace{-2.0em}
\begin{abstract}
A finite tree gives a tensor with one observation at each of several depths.
We characterize the simultaneous extraction of independent symbols by
mixed-depth cuts, both over an infinite field and by an integral routing
with an auxiliary line. A register revealed progressively measures the
Hausdorff or intermediate dimension deficit. Revealing it in advance
measures the box dimension deficit. For full prefixes we prove a
sharp logarithmic correction at the critical slope, even allowing
arbitrary linear maps over any field. The corresponding optimization of
collinear tensor prices is an entropy problem. Its approximation by covers
in the $m$-fold Cartesian power, down to scale $2^{-n}$, has a sharp
uniform threshold at $m/\log\log n\to\infty$.

For one fixed algebraic system of eight exponentially separated plane
homotheties there is a compact sub-self-similar set carrying a probability
of information dimension two, although every finite Cartesian power has
Hausdorff dimension equal to the number of factors. More generally, for
exponentially separated scalar systems in any dimension we determine
the joint range of the symbolic entropy-to-contraction ratio, the largest
ergodic image dimension, and the Hausdorff, packing and two box dimensions.
All admissible values occur with mixing symbolic dynamics.
\end{abstract}

\tableofcontents

\section{Introduction and results}\label{sec:intro}

At a fixed resolution a set can look large in three different ways.
It may meet many cells at each depth. A single distribution on the finest
cells may have large entropy at every depth. Or one may be able to keep
the mass of \emph{every} cell small, with a common exponent. We give
finite algebraic tests for these distinctions and investigate the cost
of passing from the second property to the third.

All logarithms are to base two unless written $\ln$. We work with a
nonempty compact set $K$, placed by a fixed change of origin and scale
in $[0,1)^d$. Let $\pi_i$ be the label of the half-open dyadic cube of
side $2^{-i}$. On $K^m$ the label includes all $m$ coordinates at the
same depth. For a nonempty finite set $I$ of positive depths put
\begin{align}
 S_I(K)&=\max_{\mu\in\PP(K)}\min_{i\in I}\frac{\ent(\pi_i\mu)}i,
 \label{eq:S}\\
 D_{m,I}(K)&=\max_{\nu\in\PP(K^m)}\min_{i\in I}
 \frac{-\log\norm{\pi_i\nu}_\infty}{mi}.\label{eq:D}
\end{align}
Here $\PP$ denotes probability measures and $\ent$ is Shannon entropy
in bits. Both maxima are finite-dimensional optimizations.
We allow \emph{any} coupling in \eqref{eq:D}. Define
\[
 \ssK(K)=\sup_{\mu\in\PP(K)}
       \liminf_{i\to\infty}\frac{\ent(\pi_i\mu)}i.
\]
Thus the entropy is averaged in space before the lower limit in scale.
Set $n=\max I$ and $a=\min I$. Depth intervals in subscripts mean their
intersection with the integers.

\begin{thm}[Simultaneous scales]\label{thm:uniform}
For an absolute $C$,
\begin{equation}\label{eq:mainrate}
 0\le S_I(K)-D_{m,I}(K)\le
 C(d+1)\sqrt{\frac{\log(2+\log(n/a))}{m}}.
\end{equation}
The numerator may be replaced, up to a constant, by $\log(2R)$, where
$R$ is the number of intervals $[2^j,2^{j+1})$ meeting $I$.
For each fixed $m$,
\begin{equation}\label{eq:double}
 \lim_{a\to\infty}\lim_{n\to\infty}S_{[a,n]}(K)=\ssK(K),\qquad
 \lim_{a\to\infty}\lim_{n\to\infty}D_{m,[a,n]}(K)
             =\frac{\dimH K^m}{m}.
\end{equation}
For $1\le m\le(\log n)^{1/10}$ the order in \eqref{eq:mainrate}, capped at
one for fixed $d$, is necessary even on finite sets and depth intervals
with $a=\lceil(\log n)^3\rceil$.
\end{thm}

We use \emph{exponential separation} for a finite list of maps
$S_j(z)=r_j z+t_j$ on $\R^d$, $0<|r_j|<1$ with real $r_j$, in the
following sense. For some $c>0$ and infinitely many common lengths $n$,
different words of length $n$ with the same signed multiplier have
translation vectors at distance at least $c^n$. A compact nonempty
$K\subseteq\bigcup_j S_j(K)$ is sub-self-similar \cite{Falconer}.
For a subshift $X$, use the coding map $\Pi$ on the nonnegative
coordinates and write $K=\Pi X$. Such a $K$ is sub-self-similar.
A two-sided subshift is called mixing here if any two words occur with
every sufficiently large intervening length. We do not require any
invariant measure of full support.

\begin{thm}[Order of limits]\label{thm:powers}
For every $d\ge2$ there is a fixed list of $d2^d$ algebraic
homotheties of ratio $1/2$, exponentially separated at every length,
with the following properties. Write $l_n=\log(2+\log n)$.
\begin{enumerate}
\item For every positive integer function $M(n)=o(l_n)$ there is a
mixing $X$ for which a single probability on $K=\Pi X$ has information
dimension $d$, yet
\[
   \dimH K^m=m\quad(m=1,2,\ldots),\qquad
   \sup_{1\le m\le M(n)}\abs{D_{m,[a_n,n]}(K)-1}\longrightarrow0
\]
for some $a_n\to\infty$. Both intermediate dimensions are $d$ at every
positive parameter. Also $\dimP K=d$.
\item For $M(n)=O(l_n)$ the same conclusions hold with the information
dimension assertion replaced by $\ssK(K)>1$.
\item In the other direction, for every compact set with $\ssK(K)=d$
and every $c>0$,
\[
  \lim_{a\to\infty}\liminf_{n\to\infty}
       \inf_{m\ge c l_n}D_{m,[a,n]}(K)=d .
\]
\end{enumerate}
The examples in the first two parts have the same set of invariant
probabilities on the full shift.
\end{thm}

In particular, the necessary and sufficient condition on $m=m(n)$ for
$S_I-D_{m,I}\to0$ for every $K$ and every choice of $I$ with $\max I=n$
is $m(n)/l_n\to\infty$, already in the plane. For necessity apply the
second part on a bounded-ratio subsequence, using a fixed multiple of
$l_n$ as the envelope on all lengths. In the first part the two orders
of limits give
\begin{equation}\label{eq:noncomm}
 \lim_m\lim_a\lim_n D_{m,[a,n]}=1,\qquad
 \lim_a\lim_n\lim_m D_{m,[a,n]}=d .
\end{equation}
Mixed-depth covers are essential here. Allowing only a fixed positive
fraction of the final depth as the earliest observation makes the
right-hand side of \eqref{eq:mainrate} tend to zero whenever $m\to\infty$.

Our second geometric result describes how flexible the class of examples
is. Write $\chi_\mu=-\int\log|r_{x_0}|\,d\mu$ and put
\begin{align*}
 \tau&=\max_{\mu\ {\rm ergodic\ on}\ X} h_\mu/\chi_\mu,
 &V&=\sup_{\mu\ {\rm ergodic\ on}\ X}\dimH\Pi_*\mu,\\
 H&=\dimH K,\qquad P=\dimP K,
 & L&=\dl K,\qquad U=\du K .
\end{align*}
Here the Hausdorff dimension of a measure is the infimum over Borel sets
of full measure. The ergodic images used below are exact dimensional
\cite{FH}. We write $\di,\da$ for lower and upper intermediate
dimensions in the convention of \cite{FFK}.

\begin{thm}[Joint range]\label{thm:range}
In dimension $d\ge1$, for scalar systems with exponential separation
and subshifts as above the precise conditions are
\begin{equation}\label{eq:range}
 0\le\tau<\infty,\qquad
 \min(1,\tau)\le V\le H\le\min(P,L)\le\max(P,L)\le U\le\min(d,\tau).
\end{equation}
Every allowed tuple is attained with a mixing two-sided subshift,
algebraic translations, common ratio $1/2$, and
$\di K=L,\ \da K=U$ simultaneously for $0<\theta\le1$.
For $d\ge2$ and $\tau\le d$ the list may always be the one in
Theorem~\ref{thm:powers}. A fixed finite list suffices on any bounded
range of $\tau$. For fixed $\tau,V$ all four remaining dimensions may
vary over their allowed range with the \emph{entire set of invariant
probabilities} unchanged, viewed on the common alphabet.
In the examples $V$ is attained.
\end{thm}

For arbitrary compact sub-self-similar sets of such systems one obtains
the four equal values below one, and the full usual range of the four
dimensions from one up to $d$. This follows by using the space of all
addresses whose suffixes code into the set. The claim about invariant
probabilities concerns the chosen presentation $X$. It does not refer
to this possibly larger space of addresses. Also, $d-1$ in
\eqref{eq:noncomm} is the largest possible gap in this class. Indeed,
if $H<1$ then $U=H$, and otherwise
$\dimH K^m/m\ge H\ge1$ by the product of Frostman measures.

\paragraph{A question on Cartesian powers.}
Theorem~\ref{thm:powers}(i) gives a compact example for the last
question on p.~35 of Zindulka \cite{Zin}. In his notation,
\[
  \dim_{\pi\mathrm H}K=\lim_{m\to\infty}\dimH K^m/m=1,\qquad
  \underline{\dim}_{\mathrm P} K
    =\inf_{K=\bigcup_j E_j}\sup_j \dl E_j=d,
\]
where the infimum is over countable covers and the second quantity
is the lower packing dimension. Indeed, take the probability of
information dimension $d$ in that theorem. The closure of some
$E_j$ has mass $p>0$. If $N_i$ dyadic cells of depth $i$ meet that
closure, conditioning on membership bounds the entropy by
$1+p\log N_i+(1-p)di$. Thus $\log N_i/i\to d$. Closure changes
the grid count by a bounded factor, so $\dl E_j=d$.

\subsection*{Prices and registers}
A prefix tensor records the whole leaf at one site and its ancestors
at the other sites. The metric weights between consecutive sites can
be varied. We show that minimizing the associated collinear price
under a normalization gives $S_I$. A finite extraction problem gives
$D_{m,I}$ up to integer rounding. One may read fresh independent bits
through a fine-to-coarse auxiliary line, or use general linear maps over
an infinite field without that line. The same cut criterion works in
both cases. The integral construction uses only zeroes and ones.

There is also a comparison with a full cube of addresses. If a binary
register is opened progressively, its least bit rate is the dimension
deficit for Hausdorff or intermediate dimension. If the entire register
is visible from the beginning, its least rate is the corresponding
box dimension deficit, even when all earlier depths are also read.
The progressive critical slope needs a logarithmic correction for full
prefixes in general (Theorem~\ref{thm:critical}). The proof gives an
exact integer test for unrestricted linear maps on level-homogeneous
trees. Section~\ref{sec:near} gives a pair of mixing examples whose length-$n$
languages agree up to polynomially many reversible editing rules.
The two progressive costs differ by $d-1$ bits per depth.

\subsection*{Context}
Falconer \cite{Falconer} proved equality of Hausdorff and box dimensions
for sub-self-similar sets under the open set condition. Zhang
\cite{Zhang} constructed a countable example with unequal dimensions
in $\R^9$ and announced a positive-dimensional example with exponential
separation in the plane. Our interest is the range of simultaneous
values and what is invisible to fixed-length and invariant data.
For the one-dimensional projection input we use Jordan and Rapaport
\cite{JR}. The flexibility of intermediate dimensions of general
sets is studied in \cite{BR}. We use their standard scale convention,
also recalled below.

Liu, Pessil, Shi and \'Spiewak \cite[Theorem A and Proposition 4.8]{LPSS}
identify the mean Hausdorff dimension of a full shift with the supremum
of lower information dimensions and prove a multiscale block Frostman
lemma. On a Euclidean alphabet their supremum is $\ssK(K)$, since the
dyadic entropy and the least entropy of a partition at a comparable
scale differ by a bounded amount. Our question concerns the uniform
error for a finite number of copies as the range of depths grows.
Theorem~\ref{thm:uniform} bounds it in terms of the number of
doubling blocks. Theorem~\ref{thm:powers} tests the resulting threshold
on a fixed algebraic system.

The price question is motivated by the tensor comparison problems of
\cite{Euclidean,ATG,SAC,Curve} and by the problem of comparing
several prices on a single path. We specify the three
price rules we need and prove the formula for our tensors directly.
We use no existence theorem for a spectral extension, no assertion
that a collection of limiting prices implies a finite integral
restriction, and no conjectural arithmetic classification. The underlying
finite geometry can equally be defined without reference to a price.
The examples test the effect of a common choice across different depths.

\section{Finite trees and integral extraction}\label{sec:tree}

Consider a finite rooted tree $\trr$ with all leaves at level $r\ge1$.
Write $V_j$ for its $j$th level and $w|j$ for the ancestor of a leaf
$w$. Take sites $0,1,\ldots,r,*$, with a trivial factor wherever no
index is specified. Define
\[
 T(\trr)=\sum_{w\in V_r} e_w^{(0)}\otimes
               \bigotimes_{j=1}^r e_{w|j}^{(j)},\qquad
 \wire_b^{(u,v)}=\sum_{h=1}^b e_h^{(u)}\otimes e_h^{(v)} .
\]
Tensor products group factors at each site. A restriction $S\rr T$
means that local matrices, one per site, take $T$ to $S$. The notation
$\zz$ requires integer entries. No permutations between distinct
sites are allowed. We call $\wire_b$ a line of width $b$.
For positive integers $b_1,\ldots,b_r$ set
\[
 B_0=1,\quad B_j=\prod_{h=1}^j b_h,\quad M_j=B_r/B_j,\qquad
 S(b)=\bigotimes_{j=1}^r\wire_{b_j}^{(0,j)} .
\]
The $j$th site of $S(b)$ records just the new symbol. A cut is a family
of non-root vertices meeting every path to a leaf, including possibly
the leaf. Put
\[
 W_s=\wire_s^{(0,r)}\otimes
             \bigotimes_{j=2}^r\wire_s^{(j,j-1)}
                    \otimes\wire_s^{(1,*)}.
\]

\begin{thm}[Mixed cuts]\label{thm:cuts}
The following are equivalent.
\begin{enumerate}
\item For every cut $\CC$,
\begin{equation}\label{eq:cut}
       \sum_{v\in\CC}\frac1{B_{|v|}}\ge1 .
\end{equation}
\item There are $B_r$ distinct selected leaves with at most $M_j$
below any level-$j$ vertex.
\item $S(b)\rr T(\trr)$ over an infinite field.
\item For some $s\ge1$,
\begin{equation}\label{eq:wire}
 S(b)\otimes\wire_s^{(0,*)}\ \zz\ T(\trr)\otimes W_s .
\end{equation}
\end{enumerate}
In the third condition any infinite field works. In the fourth one
can take $s\mid M_1$ and use partial functions on bases, sending
unused inputs to zero. In particular the same matrices work after
every change of coefficient ring.
\end{thm}

\begin{proof}
Remove redundant vertices of a cut. Decompose $T$ into sums below its
individual vertices. Below a vertex at level $j$, the factors at
$1,\ldots,j$ are fixed. For \eqref{eq:wire} this group together with
$*$ has just one incoming line of width $s$. Thus after the local
maps its vectors lie in a subspace of dimension at most $s$. The
remaining sites other than $0$ have total target dimension $M_j$.
The rank separating $0$ from all other sites for the contribution
of this vertex is at most $sM_j$. The output has rank $sB_r$, proving
\eqref{eq:cut} by addition. This argument works over any field, with
$s=1$ in the third condition. It explains the order of the sites
in $W_s$.

Put capacity $M_j$ at each vertex, also at the root. The largest
number of leaves selectable in a subtree is the minimum of the
capacity there and the sum of the corresponding numbers in the child
subtrees. All smaller nonnegative integers are feasible by deletion.
Starting with one at each leaf gives exactly the recursion for
the minimum cut capacity when the top of the subtree is allowed.
At the root the test for attaining $B_r$ is \eqref{eq:cut}.

Take such a selection and let $a_v$ count selected leaves below $v$.
Use
\[
 s=\mathop{\rm lcm}_{1\le j\le r,\ v\in V_j}
     \frac{M_j}{\gcd(M_j,a_v)},\qquad
       r_v=\frac{s a_v}{M_{|v|}} .
\]
All the denominators divide $M_1$. The integers $r_v$ are between
zero and $s$, with $r_v=s$ at the root and each selected leaf.
At a parent $u$ at level $j-1$ one has
\begin{equation}\label{eq:local}
 \sum_{v\text{ child of }u}r_v=b_j r_u .
\end{equation}
Choose any bijection of the disjoint union of these child state sets
onto $[b_j]\times[r_u]$, where $[k]=\{1,\ldots,k\}$.
Site $j$ knows the child $v$ and hence $u$. It sends the incoming
state and this label to the output digit and the state on the line
towards the parent. Use zero outside the chosen states. Composition
gives a bijection from selected leaves with a starting state to all
digit strings with a final state. Site $0$ sees the starting data
and uses this same permutation to supply its indices. Summing internal
line states now proves \eqref{eq:wire} with coefficient one at every
required entry.

For the version without the auxiliary line over an infinite field
$\mathbb F$, choose vectors $x_v\in\mathbb F^{b_j}$ at each level $j$.
Write $y_v$ for the tensor product of these vectors along the path to
$v$, starting from the scalar one at the root. We claim we can ensure
for every $J\subset V_j$ that
\begin{equation}\label{eq:hall}
 M_j\rank(y_v)_{v\in J}\ \ge\sum_{v\in J}a_v .
\end{equation}
It holds at the root. Given the previous level, the possible $y_v$
form the subspace $U_v=y_{\mathrm{par}(v)}\otimes\mathbb F^{b_j}$.
Generic choices attain simultaneously the ranks
\begin{equation}\label{eq:rado}
 \min_{I\subset J}
      \left(\#(J\setminus I)+\dim\sum_{v\in I}U_v\right).
\end{equation}
Indeed, independent representatives of a finite family of subspaces
exist when every sum has dimension at least the number of terms
(the linear form of Rado's theorem \cite{Rado}). To see sufficiency,
if a nonempty proper family is tight, solve on it first and pass to
the quotient by its sum. If none is tight, choose a nonzero vector
in one space and quotient by its span. The remaining inequalities
follow from the unit slack. This proves the assertion by induction,
the singleton case being immediate. For a proposed rank $q$ as in
\eqref{eq:rado} add the same space of dimension $\#J-q$ in direct sum
to each $U_v$. Independent representatives project to rank at least
$q$, and the reverse bound is immediate. The product of one successful
minor for each $J$ is a nonzero polynomial and hence admits a nonzero
evaluation over $\mathbb F$.

Multiply \eqref{eq:rado} by $M_j$. The first term pays for the
$a_v$ outside $I$. The second term becomes $M_{j-1}$ times the
rank of the distinct parent vectors for $I$, paying for the remaining
$a_v$ by induction. This proves \eqref{eq:hall}. The selected leaf
columns are a basis. Use $e_v\mapsto x_v$ at each observation and
the inverse transpose on selected labels at site $0$, killing the
others.
\end{proof}

\begin{cor}[Shared choices]\label{cor:common}
On a locally finite tree with fixed $b_j$, the observation maps
in the rational-field assertion can be made integral and fixed
simultaneously for all finite horizons satisfying the cuts. Only
the decoder at $0$ needs to depend on the horizon and use rationals.
For finitely many such horizons one can also use common integral
transition matrices for \eqref{eq:wire}, with a possibly larger $s$.
\end{cor}

\begin{proof}
At each level demand all the ranks \eqref{eq:rado}. This has no
dependence on the counts $a_v$ and can be done over $\Z$ by polynomial
avoidance. For the second assertion retain all coordinates of $x_v$
as indeterminates. At each requested horizon take the nonzero
determinant of one selected square matrix. Order variables
lexicographically, with deeper levels first. Every nonzero square
minor of the path columns at a given level has leading coefficient
$1$ or $-1$. Indeed, expand by grouping rows with the same last symbol.
Different assignments of the columns to these groups use different
monomials at the last level. A nonzero coefficient is, up to sign,
a product of minors from the previous level, since repeating a parent
in a group kills its determinant. Induction from the root proves the
claim, even for products with shared lower-level variables.

The product of the requested determinants thus has a unit leading
coefficient. Substitute descending powers of one variable $z$, with
exponents successive place values in a base larger than every variable
degree of the product. After a change of sign this gives a monic
polynomial $f$. If it is constant the determinants are already units.
Otherwise in $\Z[z]/(f-1)$ they are all units. This is a free integral
module of rank $s=\deg f$. Replace each coordinate by its multiplication
matrix in the power basis and pass its state along the line from fine
to coarse. The resulting block array of selected columns is the regular
representation of the original square matrix over the quotient, hence
has an integral inverse. As before its inverse transpose at $0$
finishes the restriction. This second construction need not use
zero-one matrices.
\end{proof}

\begin{rem}
The auxiliary line has not been discarded in the assertion over
$\Z$. Whether the cut condition alone gives an unassisted integral
restriction to $S(b)$ is a separate question. In the next section
the stronger target recording the entire prefix behaves differently.
\end{rem}

\section{Full prefixes and the time of a register}\label{sec:register}

Let $\mathcal B$ have $b_j$ children at every level-$(j-1)$ vertex.
For $T(\mathcal B)$ each site sees the whole prefix, so forgetting its
earlier entries gives $S(b)$. A cut condition cannot suffice for the
stronger target without some modification.

\begin{prop}\label{prop:full-obstruction}
There are trees satisfying \eqref{eq:cut} for which
$T(\mathcal B)\rr T(\trr)$ fails over every field.
\end{prop}
\begin{proof}
Use three binary levels in the target. In the source use three
first-level vertices with respectively $3,3,2$ leaves below them,
grouping these leaves at level two into groups of at most two.
All eight may be selected. For a restriction to exist, the eight
pure columns on the three observation sites after the maps must
be independent and span the eight target columns. This follows by
flattening away from $0$. A nonzero pure column in that span must
have its first factor supported on a single first digit. Indeed,
its coordinate support is a Cartesian product, while each final
label forces the preceding labels. The source columns below a common
first vertex must therefore use the same first digit. The two groups
of four columns required in the target cannot be formed from
$3,3,2$.
\end{proof}

Give the source a register with $0\le k_1\le\cdots\le k_r$ binary
digits visible at successive sites. Its tree $\mathcal R_k$ consists of
prefixes of a free $k_r$-bit string, read at lengths $k_j$. Use the
levelwise product $\trr\times\mathcal R_k$. In particular, $k_j=k$
for every $j$ gives $2^k$ copies with the copy label at every site.
At any vertex its register extensions are nested. This operational
condition will matter in the limit.

\begin{lem}[Rounding to full prefixes]\label{lem:round}
A necessary condition for a restriction from the product tree,
even just to $S(b)$ with the line of \eqref{eq:wire}, is
\begin{equation}\label{eq:visible}
             \sum_{v\in\CC}\frac{2^{k_{|v|}}}{B_{|v|}}\ge1
                     \quad\text{for every cut of }\trr.
\end{equation}
It suffices for that line-assisted target, and also for the
infinite-field target $S(b)$ without the line. For the unassisted
full-prefix target, it suffices to increase $k_j$ by
$\lceil\log(4(j+1)^2)\rceil$ for all $j$, or by the common
$\lceil\log(2r)\rceil$.
\end{lem}

\begin{proof}
Repeat a cut at all visible register labels for necessity. For
sufficiency use the cut recursion with real capacities
$2^{k_j}/B_j$ to get a probability on leaves with mass at most this
capacity under each vertex. In detail, compute the minimum cost
at each vertex upwards as before, then split the unit root mass
down the tree within the computed bounds. Give the added register
independent uniform bits. The product law has mass at most $1/B_j$
at each vertex and therefore satisfies \eqref{eq:cut} on the product.
Apply Theorem~\ref{thm:cuts}.

More generally suppose the unaugmented tree has a law with vertex
masses at most $c_j/B_j$ and $\sum_j c_j2^{-k_j}<1$. Give the
product leaves consecutive intervals of their probabilities in
lexicographic order, keeping every subtree contiguous. Put one point
for each target leaf in target order inside the unit interval.
Where successive target leaves first separate at level $j$, leave a
gap strictly larger than $c_j2^{-k_j}/B_j$. There are at most $B_j-1$
such gaps, so the total can be made less than one, avoiding the finite
set of endpoints. A source level-$j$ interval cannot meet points
with two different target prefixes of length $j$. In fact at least
one intervening gap is at a level $h\le j$, and the common source
ancestor interval at level $h$ is already too short to contain it.
This gives a well-defined prefix map on the selected paths and a
bijection on selected leaves. Use this bijection at $0$, killing
unselected leaves. Unused observation labels can be sent to any
children of their assigned parents. Either increase of $k_j$ in the
statement makes the sum strictly less than one.
\end{proof}

For the geometric applications use a tree of occupied dyadic cells at
depths $i\in I$ in increasing order, with the initial vertex at depth
zero. Use $B(i)=2^{di}$ for the full cube, so jumps in $I$ may transmit
several bits per coordinate. Denote its tree by $\cube_I$ and the
source by $\trr_I(K)$. Use $k(i)$ for the visible register length.
Say a rate $\gamma\ge0$ is feasible on a sequence of such observations
if $k(i)\le C+\gamma i$ with $C$ independent of $I$, and
\begin{equation}\label{eq:cubetarget}
 T(\cube_I)\ \zz\ T(\trr_I(K)\times\mathcal R_k)
\end{equation}
at each required horizon. We minimize by taking the infimum.
A weaker version replaces the left side by the new symbols and
allows the auxiliary line on the two sides as in \eqref{eq:wire}.

\begin{thm}[Progressive and prepaid rates]\label{thm:rates}
Both versions of the rate give the following answers.
\begin{enumerate}
\item With every depth $1,\ldots,n$ observed for all large $n$, the
infimum is $d-\dimH K$. In \eqref{eq:cubetarget} one can require a
single system of prefix-preserving observation functions for all
horizons, with a separate leaf decoder.
\item With $I=[\theta n,n]$, $0<\theta\le1$, for all large $n$ the
infimum is $d-\di K$. For infinitely many $n$ it is $d-\da K$.
\item If the register is prepaid, meaning $k(i)=k(n)$ and the budget
is $k(n)\le C+\gamma n$, observing all depths gives $d-\dl K$
and $d-\du K$ for the same two quantifiers, respectively.
\end{enumerate}
For $0\le t\le d$ the exact endpoint $\Hs^t(K)>0$ is equivalent
to feasibility for all $n$ with $k(i)=C+\lceil(d-t)i\rceil$
in the weaker version, with some integer $C\ge0$.
One may instead require the rational new-symbol version of
Corollary~\ref{cor:common}.
\end{thm}

\begin{proof}
Put
\[
 F_I(t)=\min_{\CC}\sum_{v\in\CC}2^{-t i(v)}
\]
where $i(v)$ is the actual depth. The cuts are precisely dyadic covers
using those depths, after removing repetitions and redundancies.
The infimum of $F_{[1,n]}(t)$ over $n$ is positive exactly when the
$t$-dimensional Hausdorff content is positive, equivalently
$\Hs^t(K)>0$. Indeed cubes give covers of comparable diameters.
In the reverse direction take an open ball cover of small cost, pass
to a finite subcover by compactness and use a bounded number of
comparable dyadic cells for each ball. The case $t=0$ is immediate.

For $0<\theta\le1$ the intermediate dimensions use covers with
diameters between $\delta^{1/\theta}$ and $\delta$. For the lower
dimension arbitrarily small scales with arbitrarily small cost
suffice. The upper dimension requires small cost for all sufficiently
small scales. One can use $\delta=2^{-\theta n}$ and depths
$[\theta n,n]$ since varying $\delta$ to a neighboring grid value alters
both bounds by bounded factors. Enlarge undersized sets and subdivide
oversized ones at the endpoints, with a bounded cost factor. The
same argument using boundedly many comparable cubes per set and
conversely gives the dyadic formulation. In particular for $t$ below
the lower dimension $F_I(t)$ stays bounded away from zero eventually,
and for $t$ below the upper dimension it does so along a subsequence.
Conversely either positive lower bound gives the corresponding
dimension at least $t$.

Now \eqref{eq:visible} bounds $F_I(d-\gamma)$ below by $2^{-C}$.
In the other direction a positive lower bound for $F_I(t)$ permits
$k(i)=C+\lceil(d-t)i\rceil$ in \eqref{eq:visible}. The extra bits
for full prefixes in Lemma~\ref{lem:round} are absorbed by an
arbitrarily small increase of the slope and a fixed constant.
This proves the first two assertions and the endpoint. With all
depths observed we can choose the same nondecreasing schedule for
all $n$. Extend the finite prefix functions to all source vertices
preserving ancestry as in the lemma. Restriction to fewer levels
preserves surjectivity there. A diagonal subsequence of these finite
choices gives the asserted simultaneous functions. This does not
require consistent choices of a right inverse at $0$.

Finally write $N_n$ for the number of occupied finest cells.
The last cut requires at least $2^{dn}/N_n$ prepaid copies. Uniform
mass on those cells gives a level-$i$ bound of
$2^{d(n-i)}/N_n$. Thus strictly more than $n2^{dn}/N_n$ copies
suffice for the full target by the interval construction. Rounding
to the next power of two and taking the appropriate limits proves
the last assertion.
\end{proof}

\section{The sharp logarithmic cost at the critical slope}\label{sec:critical}

For full prefixes, the change from a constant additive budget to
the summable overhead in Lemma~\ref{lem:round} is significant.
In a level-homogeneous tree we can test every possible linear
restriction by a succession of \emph{integer} parts.

\begin{lem}[Support surplus]\label{lem:surplus}
Let $E$ be an $N$-dimensional vector space over any field. Let $f_i$
be finitely many linear forms, with integer weights $w_i$ of either sign.
If
\[
             \sum_{i:f_i(x)\ne0}w_i>0\quad(x\ne0),
\]
then $\sum_{i:f_i\ne0}w_i\ge N$. Consequently, for any $A$ linear
forms on the space of $B\ge1$ coordinates, there is a nonzero vector
$x$ with
\begin{equation}\label{eq:support}
 \#\{i:f_i(x)\ne0\}\le\lfloor A/B\rfloor\,\#\supp x .
\end{equation}
\end{lem}

\begin{proof}
Use induction from dimension zero. In positive dimension choose any
nonzero $x$ and group the forms not vanishing at $x$ by their kernels.
One kernel class has total weight at least one. On restricting to
that hyperplane, exactly its class among the nonzero forms disappears.
The strict comparison still holds there, so the induction hypothesis
gives the remaining $N-1$. For \eqref{eq:support} use weight one
on the $A$ forms and weight $-\lfloor A/B\rfloor$ on each coordinate
form. Strict inequality in the other direction everywhere would
imply $A-B\lfloor A/B\rfloor\ge B$.
\end{proof}

Write $\mathcal A(a),\mathcal B(b)$ for regular prefix trees with
$a_j,b_j$ children respectively at step $j$. The branching number
may vary between levels. A direct sum of $C$ source copies has the
copy index visible to every site.

\begin{thm}[Integer test over every field]\label{thm:floor}
The full-prefix restriction
\[
 T(\mathcal B(b))\rr T(\mathcal A(a))^{\oplus C}
\]
is possible over a field if and only if
\begin{equation}\label{eq:floor}
   w_0=C,\qquad w_j=\left\lfloor\frac{a_j w_{j-1}}{b_j}\right\rfloor,
              \qquad w_n>0 .
\end{equation}
When it is possible, partial functions on bases suffice over $\Z$.
\end{thm}

\begin{proof}
For sufficiency, put $w_{j-1}$ source prefixes over each retained
target parent. Split their $a_jw_{j-1}$ children into $b_j$ groups
of size $w_j$, discarding the excess. At the last level select one
source leaf for each target leaf, using the decoder at $0$.
This is consistent at every observation.

Conversely contract the proposed identity successively at the
observation sites from coarse to fine, using covectors chosen on
the target. Call a prefix active if the product of all previous
evaluations on its path is nonzero. If there are $p$ active source
parents and $q>0$ active target parents with $p\le w_{j-1}q$, vary
the next target covector on the $qb_j$ active children and set its
other entries to zero. By the local linear map, each of the $pa_j$
source children has a linear form on these coordinates. By
Lemma~\ref{lem:surplus} a choice leaves $q'>0$ target children
and at most
\[
          \left\lfloor\frac{pa_j}{qb_j}\right\rfloor q'
                         \le w_j q'
\]
source children active. At step zero take $p=C$, $q=1$.
After all contractions at least one target leaf is active. The target
vector at $0$ is nonzero because the leaf labels there are distinct.
If $w_n=0$ all source products vanish even before applying the
decoder. This contradiction proves necessity. The argument uses no
generic covector and applies also to finite fields.
\end{proof}

\begin{thm}[Critical coefficient]\label{thm:critical}
Let $K$ be the $d$-fold Cartesian power of the base-four Cantor set
with digits $0,1,2$, and let $t=d\log_4 3$. Then
$0<\Hs^t(K)<\infty$, but for every constant $C$ the full-prefix
comparison \eqref{eq:cubetarget} at all depths through $n$ fails
for all sufficiently large $n$, even over any field, with the budget
\begin{equation}\label{eq:log}
                    k(i)\le C+(d-t)i+\log(i+1).
\end{equation}
For every compact set of positive $t$-measure, replacing the coefficient
of $\log(i+1)$ by any fixed number greater than one suffices with
some $C$. If an extra register is instead prepaid at the first
observation, on top of $\lfloor(d-t)i\rfloor$ progressive bits,
the minimal number of extra bits for this example at horizon $n$
is $\log n+O_d(\log\log n)$.
\end{thm}

\begin{proof}
The digit cylinders are separated at comparable scale, giving the
measure assertion directly by their uniform law and counts.
Keep only the even depths. Any solution restricts to one on these
depths by testing the omitted target legs with all ones. The resulting
scalar factors on source paths can be absorbed at $0$, which sees
the whole leaf. Here we can take $n$ even. For an odd horizon the
same reasoning applies by first restricting to the preceding
horizon: fix one continuation per target leaf at that horizon by
projection at $0$, test all later observations with ones, and combine
source extensions by summing their weighted decoder columns.

At depth $2j$ the grid reads exactly the first $j$ base-four digits
in every coordinate, since the rescaled tail is at most $2/3$.
Put $q=3^d$, $b=4^d$ and
\[
 h_0=0,\qquad h_j=\lfloor C+(2d-\log q)j+\log(2j+1)\rfloor\quad(j\ge1).
\]
Increasing $C$ to be nonnegative does no harm. It suffices to rule
out this largest register, as smaller nested registers can be
obtained by retaining their initial bits at each observation and
selecting one extension at $0$. In \eqref{eq:floor} start at
$w_0=1$ with arities $a_j=q2^{h_j-h_{j-1}}$ and $b_j=b$. Put
\[
   \lambda_j=q^j2^{h_j}/b^j\asymp_C j+1,\qquad
   e_j=a_j w_{j-1}-b w_j\in\{0,\ldots,b-1\}.
\]
If the integers $w_j$ remain positive, telescoping gives
\begin{equation}\label{eq:telescope}
       \sum_{j=1}^m\frac{e_j}{b\lambda_j}
                   =1-\frac{w_m}{\lambda_m}<1 .
\end{equation}
A string of $L$ consecutive zero remainders ending at $j$ implies
$q^L\mid w_j$ by multiplying the equalities and using coprimality
with $b$. But $w_j\le\lambda_j$ by \eqref{eq:telescope}. Hence
in $N<j\le2N$ every such string has length $O_C(\log N)$, and
at least a constant times $N/\log N$ remainders are positive
for large $N$. The block contributes at least a constant times
$1/\log N$ to \eqref{eq:telescope}. Sum on dyadic $N$ to contradict
the bound. Reaching zero is irreversible.

For the positive assertion take a mass bound $C'2^{-ti}$ at every
cell by Frostman's lemma or the cut argument. The sum of the gap
budgets in Lemma~\ref{lem:round} is less than one for sufficiently
large $C$, since $\sum_i(i+1)^{-1-\eps}<\infty$.
For the prepaid version take $h_j=\lfloor(2d-\log q)j\rfloor$,
$\lambda_j\asymp1$ and $w_0$ equal to the prepaid copy number $D$.
The right side of \eqref{eq:telescope} becomes $D-w_m/\lambda_m$.
There are $O_d(D)$ positive remainders and all zero strings have
length $O_d(\log(D+1))$. Thus $n\ll_d D\log(D+1)$ whenever the
comparison succeeds. Conversely $O_d(n)$ copies suffice by the
same interval construction, including the odd observations.
Taking logarithms proves the estimate. The progressive correction
$\log(i+1)$ and the prepaid correction $\log(n+1)$ therefore have
different effects.
\end{proof}

\section{Collinear prices and Cartesian powers}\label{sec:prices}

Return to an arbitrary finite tree as in Section~\ref{sec:tree}.
Arrange the sites in order $0,r,r-1,\ldots,1,*$ on a line, with
a gap of length $\lambda_j\ge0$ immediately before site $j$
and $*$ at site $1$. We state explicitly the rules for a logarithmic
price $J$ in bits.
\begin{enumerate}
\item Products at the same sites add prices, trivial legs do not matter
and integral restrictions cannot increase price.
\item $\wire_b$ at distance $x$ has price $x\log b$.
\item The price of a sum of $N$ arrays at the fixed sites is at most
the largest summand price plus $C_{\rm sites}\log N$.
\end{enumerate}
Take only nonzero arrays in these rules. A separate site at any
fixed distance past site $1$ works as well, since the extra distances
below cancel. These properties are the part of the ordinary and
finite-place price rules relevant here, after dividing natural
logarithmic prices by $\ln 2$ \cite[\S3]{Curve}. In particular
no archimedean estimate for a large integer inverse is needed.

\begin{prop}\label{prop:price}
Writing $\mu_j$ for the level-$j$ marginal of a probability $\mu$
on the leaves, any such price satisfies
\begin{equation}\label{eq:price}
      J(T(\trr))=\max_\mu\sum_{j=1}^r\lambda_j\ent(\mu_j).
\end{equation}
\end{prop}
\begin{proof}
Take $N$ copies and fix the empirical counts of the $N$ leaf labels.
These counts determine the empirical counts of the labels at every
earlier level. Let $a_j$ be the number of strings of that level type
and $a_0=1$. All strings of the full leaf type have the same number
of variants over any prescribed level-$j$ string of the induced
type, by coordinate permutations. In particular $a_{j-1}\mid a_j$.
The summand for this leaf type is a restriction of the chain of lines
of widths $a_j$ across gaps $\lambda_j$. To implement it, site $0$
supplies the leaf string, and at each step require the outgoing label
on the coarse side to be precisely the ancestor of the input string,
recording the latter at the observation site. All coefficients are
zero or one. The price is thus at most $\sum_j\lambda_j\log a_j$.
There are at most $(N+1)^{\# V_r}$ leaf types. Using the sum rule
and $\log a_j\le N\ent(\mu_j)$ for the empirical law, then dividing
by $N$ and passing to the limit, proves the upper bound.

Conversely, restrict at $0$ to that type and put $b_j=a_j/a_{j-1}$.
Every observed string has exactly $a_r/a_j$ descendant leaves.
Thus \eqref{eq:cut} holds for this induced tree, with $B_j=a_j$.
In fact its branching is regular by permutation symmetry, so one
can give the children of each parent distinct new symbols directly.
Equivalently apply Theorem~\ref{thm:cuts}, in which the identical
total lengths on the two sides of the auxiliary line cancel.
The lower bound for $N J(T)$ is
\[
       \sum_{j=1}^r\Big(\sum_{h=1}^j\lambda_h\Big)\log b_j
                     =\sum_{j=1}^r\lambda_j\log a_j .
\]
For any prescribed law choose convergent empirical types and apply
the multinomial formula, which gives $N^{-1}\log a_j\to\ent(\mu_j)$.
This proves the reverse bound.
\end{proof}

On the occupied tree at depths $I$, use $\lambda_i$ indexed by actual
depth. From concavity in $\mu$ and linearity in $\lambda$,
\begin{equation}\label{eq:minimax}
 S_I(K)=\min_{\lambda_i\ge0,\ \sum_{i\in I} i\lambda_i=1}
                   J_\lambda(T(\trr_I(K))).
\end{equation}
Indeed one can separate the compact convex downward region of
attainable coordinate lower bounds for the nonnegative entropies
$\ent(\pi_i\mu)/i$ from a point just above its maximal diagonal.
A separating normal can be taken nonnegative by downward closure.
Normalize its components as $i\lambda_i$. Equivalently use finite
dimensional minimax. Zero lengths can be taken by continuity in
\eqref{eq:price}.

For the second quantity of the introduction the real capacity
recursion in Lemma~\ref{lem:round} gives
\begin{equation}\label{eq:Dic}
 D_{m,I}(K)\ge s\quad\Longleftrightarrow\quad
        \sum_{v\in\CC} 2^{-ms i(v)}\ge1
              \quad\text{for every cut of }\trr_I(K^m).
\end{equation}
This tree is the levelwise $m$-fold product, hence also the tensor
power at the same observation sites. For $s\ge0$ choose
$B(i)=2^{\lfloor msi\rfloor}$. Theorem~\ref{thm:cuts} gives extraction
if $s\le D_{m,I}$ and requires $s\le D_{m,I}+1/(ma)$. The rounding
takes place on the cumulative number of bits, with no loss proportional
to the number of sites. By \eqref{eq:Dic}, near-optimal powers must
work \emph{simultaneously} on all mixed covers, including covers
chosen after seeing the entire tree.

\begin{lem}\label{lem:limits}
The limits in \eqref{eq:double} hold.
\end{lem}
\begin{proof}
Both inner limits exist by monotonicity in $n$, and the resulting
limits are nondecreasing in $a$. If $ms<\dimH K^m$, the dyadic
content at exponent $ms$ is positive. Decreasing the exponent
slightly absorbs the fixed positive constant as $a$ grows. If
$ms>\dimH K^m$, use finite covers by open balls of small cost at
arbitrarily small radii as in Theorem~\ref{thm:rates} and apply
\eqref{eq:Dic}. This handles $D$, also when the dimension is zero.

Any fixed probability gives the lower bound for the limit of $S$.
For the reverse, fix $a$ and extract a diagonal subsequence of the
maximizing laws on the finite label trees. The limiting consistent
probabilities give a law on infinite paths. Their nested cell closures
shrink to points of $K$, by compactness. For each depth the entropy
of the path label has passed to the limit by continuity. Given the
actual cell of the resulting point, the path label in general has
at most $2^d$ possibilities, as each coordinate uses the actual cell
or its immediate left neighbor. Thus the point law loses at most $d$
bits at every depth, which disappears in the lower information
dimension. This proves the upper bound for each fixed $a$.
\end{proof}

\section{How many copies are needed?}\label{sec:concentration}

For comparison, the hypotheses of \cite[Proposition 4.8]{LPSS}
include entropy lower bounds and a sum of exponential tails with
weights assigned to the individual scales. Here we control the
absolute error for every finite set of depths by grouping the
normalized cell information into doubling blocks.

\begin{proof}[Proof of the upper estimate in Theorem~\ref{thm:uniform}]
For any law on the product take the average $\bar\mu$ of its $m$
marginals. Min-entropy is bounded by Shannon entropy, and subadditivity
and concavity bound the joint entropy by $m\ent(\pi_i\bar\mu)$ at
each depth. This proves $D_{m,I}\le S_I$.

Take a maximizing $\mu$ for $S_I$ and define random variables for
$Z$ of law $\mu$ by
\[
       A_i(Z)=-\log \mu(Q_i(Z)),\qquad
       M(Z)=\max_{i\in I} A_i(Z)/i,
\]
where $Q_i(Z)$ is the occupied cell. The $A_i$ are nondecreasing
pointwise. Counting cells gives
$\Prb(M>d+x)\le\sum_{i\ge1}2^{-ix}$, so
$\E M^2\le C(d+1)^2$ for an absolute $C$. Draw $m$ independent
samples $Z_j$. An independent copy and independent fair signs
$\epsilon_j$ give the symmetrization bound
\begin{align*}
 \E\max_{i\in I}\left|\frac1m\sum_{j=1}^m
            \frac{A_i(Z_j)-\E A_i}{i}\right|
  &\le \frac2m\,\E\max_{i\in I}
       \left|\sum_{j=1}^m\epsilon_j\frac{A_i(Z_j)}i\right|.
\end{align*}
For clarity, Jensen allows the expectations to be replaced by the
independent copy. Exchanging each pair at random inserts the signs
and the triangle inequality gives the displayed estimate.

Condition on the samples and put $M_j=M(Z_j)$. Divide $I$ into its
$R$ nonempty doubling blocks $[T,2T)$. On such a block replace the
denominator in the absolute sum by $T$ for an upper bound. For each
coordinate, $A_i(Z_j)/T$ is an increasing function with values in
$[0,2M_j]$. Represent it as the mean of
$2M_j\ind_{\{\sigma_j\le i\}}$ by a uniform random threshold in this
range, using new thresholds for each block. A zero coordinate needs
no threshold. By Jensen it suffices to estimate the expected maximum
after this replacement. Given all thresholds, on each block we read
partial sums of signed numbers $2M_j$ in a fixed order, possibly
skipping indices. Ties can be broken arbitrarily. For either sign
the exponential maximal inequality for partial sums gives
\[
 \Prb_\epsilon\{\text{maximum absolute partial sum over all blocks}
                 \ge x\}
 \le 2R\exp\left(-\frac{x^2}{8\sum_j M_j^2}\right).
\]
Indeed $\cosh(2uM_j)\le\exp(2u^2M_j^2)$, so one may stop the
exponential supermartingale at the first crossing and optimize $u$.
No independence between the different orders is used. Integration
of the tail and Cauchy--Schwarz give the claimed order
$C(d+1)\sqrt{\log(2R)/m}$ for the original expectation.

With probability at least $1/2$ all the actual product cell
informations are therefore at least $mi(S_I-\Delta)$ with $\Delta$
twice this last bound. Condition the product law on this \emph{one}
event. At every level any cell it still charges had at most
$2^{-mi(S_I-\Delta)}$ mass before conditioning. The factor two costs
at most $1/(ma)$ in the rate. This proves \eqref{eq:mainrate}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:powers}, part 3]
Fix $0<\eps<d$. Choose a law with $\E A_i/i\ge d-\delta$ for every
$i\ge a$, where $\delta$ is arbitrarily small and $a$ can then be
increased. The right tail at a single depth gives
\[
  W_i=(d-A_i/i)_+\in[0,d],\qquad
             \E W_i\le\delta+1/(i\ln 2).
\]
For any prescribed $B>0$, the probability that the average of $m$
independent copies of $W_i$ exceeds $\eps/3$ is at most
$\exp(-Bm)$, uniformly in $i\ge a$. To achieve this choose a large
fixed $u$ and use
$\exp(ux)\le1+(\exp(ud)-1)x/d$ on $[0,d]$, then choose $\delta$
small and $a$ large. Check the resulting estimates on a geometric
grid of depths from $a$ to $n$, with ratio at most $1+\eps/(4d)$
and $O_{d,\eps}(1+\log n)$ grid points. Rounding is harmless by
taking $a$ large. The monotonicity of $A_i$ fills the gaps at a
loss at most $\eps/3$. Choose $B$ so large in terms of $c$ that
the union of the bad events has probability less than $1/2$ when
$m\ge c l_n$ and $n$ is large. The conditioning argument above
finishes the proof.
\end{proof}

\subsection{The finite lower bound}

We include a finite construction to test the square root as well as
the dependence on the number of scales. It does not require symbolic
dynamics.

\begin{lem}\label{lem:sign}
For all large integers $J$, $1\le m\le J^{1/8}$ and
$N=\lceil J^3m\rceil$, there are $J$ subsets of $[N]$, each of density
at least $1/2-\delta/10$, such that for every list of $m$ elements
with repetitions one subset contains at most $(1/2-\delta)m$ list
entries. Here $\delta=c_0\min(1,\sqrt{\log J/m})$ for a sufficiently
small absolute $c_0>0$.
\end{lem}
\begin{proof}
Use independent fair membership decisions. The density condition
fails with probability at most $J\exp(-N\delta^2/50)$ by the
exponential bound for sums of fair bits. For a fixed list let $q$
be the number of distinct labels and choose a row of the random
table. With probability at least
\[
            \frac{c_1}{q+1}\exp(-C_1\delta^2 q)
\]
exactly $\lceil(1/2+2\delta)q\rceil$ distinct labels are missing.
Indeed if $p$ is the rounded fraction, this probability is at least
$2^{-q(1-h_2(p))}/(q+1)$ by using the mode of a binomial distribution
with parameter $p$. The binary entropy satisfies
$1-h_2(p)\le C(p-1/2)^2$ on $[0,1]$ and the rounding adds only an
absolute constant in the exponent. Take $c_0<1/8$.
Conditionally the missing fraction \emph{with multiplicities} has
mean at least $1/2+2\delta$ by symmetry, hence is at least
$1/2+\delta$ with probability at least $\delta$. The chance that
some list is missed by all the tests is bounded by
\[
 N^m\exp\left(-\frac{c_1J\delta}{m+1}
                          \exp(-C_1\delta^2m)\right)=o(1).
\]
For instance choose $c_0$ so that the inner exponential is at least
$J^{-1/8}$, use $\delta\ge c_0 J^{-1/16}$ and compare with
$m\ln N=O(J^{1/8}\ln J)$. This proves simultaneous existence.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:uniform}]
Take $a=\lceil(\log n)^3\rceil$ and
$B=\lceil(\log n)^2\rceil$. Use block endpoints $a,aB,aB^2,\ldots$
up to $n$, appending $n$ if necessary. The number $J$ of blocks is
comparable to $\log n/\log\log n$, so the lemma applies. For the very
last, possibly short block, instead \emph{extend} the preceding block
to $n$, omitting any endpoint that was strictly between $n/B$ and $n$.
Thus each endpoint after the first is at least $B$ times its
predecessor. Use the resulting $J$ in the lemma.

A label in $[N]$ specifies, on each block, all $d$ bits free if it
belongs to the corresponding subset and all bits zero otherwise.
Take all such binary prefixes through $n$, completed by zeroes.
The uniform label and independent fair permitted bits give
$S_{[a,n]}\ge d(1/2-\delta/10)$ by conditioning on the label.
For every list of $m$ labels there is an endpoint $t$ where the last
block has at most $(1/2-\delta)m$ active coordinates. At that depth
the list needs at most
$2^{dmt(1/2-\delta+1/B)}$ cubes for its entire support. Cover this
way for every list. At exponent $s=d(1/2-\delta/2)$ the total cut
weight in \eqref{eq:Dic} is at most
\[
 N^m 2^{-dma(\delta/2-1/B)}<1
\]
for all large $n$, uniformly in the asserted range of $m$. The claimed
gap follows. Lemma~\ref{lem:limits} supplied the two limits.
\end{proof}

\section{The constraints on sub-self-similar sets}\label{sec:necessity}

We prove the necessity in Theorem~\ref{thm:range}. This part also
works for a closed forward invariant one-sided space of addresses,
using length-$n$ prefixes as its words $\LL_n$. For an unpresented
compact sub-self-similar $K$ take the addresses all of whose suffixes
code into $K$. This set is closed and forward invariant. Every point
of $K$ has such an address by recursively choosing its preimages
inside $K$ and using uniform contraction.

The function
\[
      p(t)=\lim_{n\to\infty}\frac1n
                   \log\sum_{w\in\LL_n}|r_w|^t
\]
exists by subadditivity and has a unique zero $t_*\ge0$ by the upper
and lower bounds on the one-step contraction exponents. For $t>t_*$
the sum of the displayed partition sums over all $n$ is finite.
Prefixes stopped at the first multiplier of absolute value at most
$2^{-j}$ have weights at least a fixed multiple of $2^{-jt}$
and give covers at comparable scale. Hence $U\le t_*$.
Exponential separation also excludes exact coincidences of different
words at a common length, since any such coincidence extends to
all larger lengths.

For every invariant measure the entropy inequality at length $n$
gives $h_\mu\le t_*\chi_\mu$ on passing to the limit. For the reverse,
choose a measure $\nu_n$ on one extension of each word with probabilities
proportional to $|r_w|^{t_*}$. Let $\bar\nu_n$ be its average over
the first $n$ forward shifts. For every fixed block length $b$,
subadditivity on disjoint blocks, averaging their $b$ initial
offsets and using concavity give
\[
 \frac{\ent_{\nu_n}(x_0,\ldots,x_{n-1})}n\le
 \frac{\ent_{\bar\nu_n}(x_0,\ldots,x_{b-1})}b+
                         \frac{2b\log\#\mathcal A}n ,
\]
where $\mathcal A$ is the alphabet. The left side is
$t_*\chi_{\bar\nu_n}+o(1)$. A weak limit point of $\bar\nu_n$
is invariant and satisfies $h_\mu\ge t_*\chi_\mu$ by letting $b$
increase. The entropy decomposition into ergodic measures gives
an ergodic maximizer. Thus $\tau=t_*$.

In dimensions at least two project the translations onto a generic
line. For a nonzero difference of translations of length-$n$
words with a common multiplier, at a good length with separation
$c^n$, the fraction of directions on which the projected distance
is less than $(c/(2\#\mathcal A^2))^n$ is at most
$C_d(2\#\mathcal A^2)^{-n}$. Sum over the pairs and the good
lengths. Almost every direction retains exponential separation,
and coding commutes with projection because all linear parts are
scalar. Apply \cite[Theorem 1.1]{JR} to the maximizing ergodic
process in this direction, or directly when $d=1$. This gives
$V\ge\min(1,\tau)$. The other inequalities in \eqref{eq:range}
follow from support and the general inequalities among dimensions.
We will use the countable-cover characterization of packing dimension
as the infimum, over countable covers by bounded sets, of the supremum
of their upper box dimensions \cite{Tricot}.

\subsection{A single fixed list}
For $d\ge2$ put $\beta=2^{1/(2d)}$, $\xi=2^{1/d}$ and use
\begin{equation}\label{eq:row}
 F_{r,x}(z)=\frac12\left(z+
      \Big(\beta+\sum_{i=0}^{d-1}\xi^i x_i\Big)e_r\right),
 \qquad 1\le r\le d,\quad x\in\{0,1\}^d .
\end{equation}
A position includes a row $r$ and $d$ bits. To check separation,
multiply the translation of an $n$-word by $2^n$. On each row
the coefficient of $\beta$ marks all positions using that row
by binary weights, and the coefficients of $\xi^i$ mark their bits.
These basis elements are rationally independent by Eisenstein's
criterion for $z^{2d}-2$. Thus a nonzero word difference gives a
nonzero coordinate in $\Z[\beta]$ before scaling back. The other
$2d-1$ conjugates have absolute value $O_d(2^n)$. Its nonzero
integer norm gives separation at least $c_d2^{-2dn}$ after scaling.

When $\tau=s\in(0,1)$ set $b=2^s$ and choose a set of positive
integers $A$ containing one with $\sum_{k\in A} b^{-k}=1$ by the
greedy expansion of one. Indeed the first digit is one, and the
successive remainders after rescaling are less than one. Use row
one with only bit $x_0$ allowed to vary. Use the closure of all
two-sided concatenations of $0^{k-1}1$, $k\in A$. A length-one
word in the code permits any sufficiently long bridge between two
completed words, giving mixing. There are at most $b^n$ length-$n$
complete concatenations since the corresponding probabilities for
independent code choices sum to at most one. A general word, after
the first one and up to the last one, is such a concatenation.
The zero runs on the two ends and the possible initial one give
at most a polynomial factor. Conversely any finite subalphabet of
codewords containing one and at least one further word has growth
rate at least $\log b'$ where $\sum (b')^{-k}=1$ on that subalphabet.
Indeed choosing codewords with these weights gives every binary
prefix of length $n$ probability at most $(b')^{-n+\max k}$
since it determines all its complete codewords. These roots tend to
$b$. Thus $\tau=s$ and necessity gives all the desired dimensions,
including the intermediate ones. At zero take a fixed point and at
one take the unrestricted binary line. For $d=1$ these same choices
use the ordinary two binary maps.

\section{Reading long runs}\label{sec:runs}

We now work with $d\ge2$ and $1\le\tau\le d$. Think of the
translations in \eqref{eq:row} as a series with weights
$2^{-1},2^{-2},\ldots$. A template specifies the row and the bits
that are free at each position. Other bits are zero. A template
permits all choices of its free bits independently. We call row
one with only $x_0$ free the idle template symbol. Time intervals
of positions start at zero and are half open. An observation at
$t$ sees the first $t$ positions to spatial accuracy $2^{-t}$.
A fixed scaling of all points changes the constants in the estimates
below by fixed factors only.

A \emph{run} consists of $m$ successive positions in one row. For
the long-run constructions the rows are used cyclically in order
$2,3,\ldots,d,1$, with nondecreasing lengths. A later appearance
of the same row starts at least $dm$ positions after the start of
the run, provided we stay in this pattern.

\begin{lem}[Readout]\label{lem:read}
For a fixed run of length $m$ beginning at $b$, any two different
choices of its digits give contributions in its row separated by
at least $c_d2^{-b-dm}$. If the next use of that row starts at or
after $b+dm$, a ball of radius $C2^{-t}$, $t\ge b+dm$, allows at
most $O_{C,d}(1)$ choices in this run once the earlier terms in
that row are fixed. Thus $q$ such readable runs with a total of
$F$ independent fair bits have joint ball probability at most
\begin{equation}\label{eq:read}
                2^{-F+O_{C,d}(q)} .
\end{equation}
Here the runs may be selected as initial runs in each row after
conditioning on other independent digits. It suffices that all
subsequent \emph{unconditioned} uses of their row obey the stated
spacing.
\end{lem}

\begin{proof}
The unscaled difference is $2^{-b-m}\sum_i a_i\xi^i$ with
$|a_i|<2^m$. It is nonzero by the degree of $\xi$ and uniqueness
of finite binary strings. Each of its $d-1$ other conjugate factors
before multiplication by $2^{-b-m}$ is $O_d(2^m)$, giving the
separation by the integer norm. The unconditioned later contribution
in this coordinate is bounded by $O_d(2^{-b-dm})$. Compare possible
run contributions to the fixed ball center after subtracting known
terms. Process the selected runs in each row chronologically.
The number of possible assignments to the selected bits multiplies
by a fixed constant at each step. Divide by $2^F$ and average any
conditioning. This proves \eqref{eq:read}.
\end{proof}

When working exclusively up to depth $t$, one can condition on every
digit at times $\ge t$. For runs ending a finite pattern one can
also simply leave out its last $d$ runs. We will do this whenever
the exterior is idle and begins using row one too soon.

\subsection{Masks}
Let $\eta=\tau-1\in[0,d-1]$. The basic balanced mask with slope
$\eta$ has
\[
 c_i=\lfloor(i+1)\eta+\alpha\rfloor-\lfloor i\eta+\alpha\rfloor
\]
extra free bits, namely $x_1,\ldots,x_{c_i}$ besides $x_0$.
Allow phases $\alpha\in[0,1)$ and the closure of their words.
Every interval of $s$ positions receives $\eta s+O(1)$ extra
bits. There are at most $O(s+1)$ different length-$s$ masks by
partitioning the phase circle at the floor discontinuities.
On a run with parameter $a$ only the first $a$ positions use
this mask, restarted at phase zero. At other positions only $x_0$
is free. The number of extra bits on a suffix of length $s\le m$
is at most
\begin{equation}\label{eq:back}
    \eta\max(0,s-m+a)+1\le(\eta a/m)s+1 .
\end{equation}
The choice to put extra digits at the beginning matters.

In counting cubes of side $2^{-t}$ for a fixed length-$t$ template,
a portion of length $s$ ending at a run boundary costs at most
$s+(\eta a/m)s+1$ bits by counting all its words. A final portion
of length $s$ cut short by the \emph{observation endpoint} costs
at most $s+O_d(1)$ bits, since its image is in a line segment of
length $O_d(2^{-t+s})$ up to the bounded tail of size $O_d(2^{-t})$.
Idle positions can always be paid for at one bit each. We use this
last-portion estimate only when the observation ends there. If
a run is artificially cut short and then followed by many idle
positions, its contribution can be resolved more finely and the
same estimate need not hold. The finite constructions below use
unabridged runs at all internal right endpoints.

\section{Mixing by separated concatenations}\label{sec:mix}

Here is a common device for passing from finite lists of observed
patterns to a mixing system. The collection of \emph{allowed lengths}
or patterns need not be finite. Individual elementary patterns are
finite nonempty words of templates, with a designated support
interval including any idle symbols they contain. Recursively join
any two previously constructed words of lengths $A,B$ by a gap of
$g$ idle symbols, taking any integer with
\begin{equation}\label{eq:spacing}
 g\ge\min(A,B)^2,\qquad g^2\ge\max(A,B),\qquad
                 g\ge f(\max(A,B)).
\end{equation}
Here $f$ is nonnegative, finite and nondecreasing.
Keep the entire joined interval. Pad finite constructions by idle
symbols in both directions and take the closure of their translates.
Fill in free digits and forget the masks. These operations give
compact two-sided shift spaces. The visible digit space $X$ is
mixing. Indeed, finite factors in the closure occur in actual finite
constructions with idle padding. They can be put strictly inside
larger constructions by joining on either side with sufficiently
large gaps. With fixed occurrences of two words, joining their two
constructions with a variable large gap supplies every sufficiently
large intervening length. All prescribed compatible bits may be kept.

\begin{lem}[Reduction in every window]\label{lem:reduce}
A window of $n$ positions in any such template agrees outside
$O(n^{4/5})$ positions with idle symbols and at most one elementary
pattern on its actual intersection with the window.
For a one-sided infinite template put it in $\mathcal E$ if every
prefix is an initial part of some idle word followed by a factor
of one elementary pattern. The following hold.
\begin{enumerate}
\item Outside $\mathcal E$ there are arbitrarily long initial
intervals on which the proportion of non-idle symbols is arbitrarily
small.
\item Fix a prefix witnessing exclusion from $\mathcal E$. Whenever
the retained elementary intersection of a longer prefix is longer
than that witness, in the reduction below it is preceded within
the window by a complete gap $g$ satisfying
$g^2\ge M$ and $g\ge f(M)$, where $M$ is the full elementary length.
\end{enumerate}
If $f(M)=2^M$, any window is either exactly an elementary intersection
with idle exterior or has at most $2\log n$ non-idle positions.
\end{lem}

\begin{proof}
Use a finite realization and descend its binary construction. When
just one child interval is visible, continue into it, leaving any
idle exterior. If neither is visible, stop. Whenever both are visible
the separating gap is fully in the window. At a gap $g>n^{2/5}$
keep a child with larger total length and change the other visible
part to idle. Its length is at most $\sqrt g$. These complete gaps
are disjoint, so the sum of the costs is at most
$\sum g/n^{1/5}\le n^{4/5}$. At the first smaller such gap the
whole node has length at most $2n^{4/5}+n^{2/5}$ by
\eqref{eq:spacing}. Erase it and stop. If we reach an elementary
pattern, its \emph{whole} intersection with the original window
has been kept. With exponential gaps one can instead stop at the
first node with both children visible. Each entire child there
has length at most $\log n$, giving the last assertion.

Suppose the retained part is longer than a fixed forbidden prefix.
At a two-child step we must have chosen the right side at least
once. Otherwise all positions before the retained part were idle
already, making the witness an elementary prefix. At the first
such choice no earlier change has occurred to the left. The gap
there satisfies the two stated bounds, and the original prefix
ending just after that gap has at most $\sqrt g$ non-idle positions,
since these are all in the discarded left child. This proves part 2.
If all long prefixes had non-idle proportion bounded below, the
retained lengths would tend to infinity by the reduction. The
first such right choices would have $g\to\infty$, giving original
prefixes of unbounded length with vanishing proportion, a
contradiction. This proves part 1.
\end{proof}

If the number of length-$n$ elementary observations with idle
exterior is $2^{o(n)}$, the whole template language has the same
bound by the binomial estimate for changing $o(n)$ positions.
In the row system a changed symbol at a fixed position makes a
translation independent of the rest of the digits. Thus the
reduction costs only $2^{o(n)}$ in covering numbers, by listing
old and new letters at those positions. Digits past $n$ require
only a fixed enlargement of the final cubes. These bounds are
uniform in window location and in the depth of the finite
construction realizing it.

\section{Realization of the joint range}\label{sec:construction}

Suppose first that $d\ge2$ and $1\le\tau\le d$. With $\eta=\tau-1$
write
\[
 H=1+h,\quad L=1+l,\quad U=1+u,\quad P=1+p,\quad V=1+v .
\]
The parameter inequalities give
$0\le v\le h\le\min(l,p)\le\max(l,p)\le u\le\eta$.
We use three families of elementary patterns. The first two use
the masks of Section~\ref{sec:runs}. For $\eta=0$ set $a=0$ in
all masks. Every pattern consists of complete cycles of the rows.

\paragraph{Equal runs.}
For each $j\ge1$ let $m=2^j$, with $dm$ runs of length $m$ and
total length $M=dm^2$. Include the pattern with
$a=\lfloor (l/\eta)m\rfloor$. We call these the regular patterns.
Also for $j=4^r$, $r\ge1$, include a sparse family of peak patterns
with
\begin{equation}\label{eq:high}
 a=\left\lfloor m\min\{1-1/j,\max(u/\eta,1/j)\}\right\rfloor .
\end{equation}
If $\eta>0$, then $a\to\infty$, $m-a\ge m/j$ and
$\eta a/m\to u$ on this family. The growing active part will ensure
a fixed set of invariant measures even when $u=0$.

\paragraph{Increasing runs.}
Include the first $dk$ runs of lengths $1,2,\ldots,dk$, for every
$k\ge1$, using $a=\lfloor(h/\eta)m\rfloor$ on a run of length $m$.
These are initial pieces of a single infinite pattern.

\paragraph{Single-position runs for an invariant process.}
Only when $V>1$, put $V=m_0+\sigma$ with $m_0=\lfloor V\rfloor$,
$0\le\sigma<1$. Use one position per row per cycle. Fix $m_0$
rows with all $d$ bits free at every cycle. For $\sigma>0$ fix
one further row on which all $d$ bits are free in the cycles marked
by the slope-$\sigma$ balanced mask, and all are zero otherwise.
On every remaining row set all bits to zero. Use all positive
numbers of cycles, starting with phase zero. The total bit count
on any $t$ consecutive positions is $Vt+O_d(1)$.

Apply Section~\ref{sec:mix} with
\begin{equation}\label{eq:rho}
 f(M)=\rho M,\quad \rho=u/p-1\quad(p>0),\qquad
               f(M)=M^2\quad(p=0) .
\end{equation}
We establish all parameters for this one space.

\subsection{Word counts and common invariant data}

In a window of length $n$ the number of equal runs from a single
pattern is at most $\min(dm,n/m+2)$, and the number of increasing
runs met is $O_d(1+\sqrt n)$ by summing the lengths of the interior
runs. A portion of one run has a row, at most one mask endpoint
and a factor of a balanced mask. There are at most polynomially
many such words at any length up to $n$. Choosing the run boundaries
as well gives $2^{O_d(\sqrt n\log(n+2))}$ possible templates.
The third family costs only polynomially many by the one varying
phase. Exterior idle symbols contribute only polynomially many
additional choices. The reduction lemma therefore gives $2^{o(n)}$
templates for the entire space. In every length-$n$ word the permitted
number of bits is at most $\tau n+o(n)$ by the mask bound, also
for a final portion cut short. This proves the symbolic entropy
upper bound $\tau$, since $\chi=1$.

Define $Y$ to be the union of the following closed invariant spaces.
\begin{enumerate}
\item For each fixed row take all digit words compatible with a
two-sided slope-$\eta$ mask, allowing any of its permitted bits
to be zero.
\item If included, take the two-sided space of the single-position
family, with its mask orbit closure and all cyclic positions.
\end{enumerate}
Every word of these spaces occurs. For the first use arbitrarily
long active intervals in \eqref{eq:high}, or just $x_0$ when $\eta=0$.
A balanced mask factor at any phase occurs in the nonnegative
orbit at phase zero. For rational slope this follows from periodicity
and the partition into equal phase intervals. For irrational slope
every finite word is constant on a half-open interval of positive
length and the orbit is dense. This also proves inclusion of the
second space. Closures introduce no new finite factors.

Conversely, for fixed $k$ there are only $o(n)$ starting positions
in any length-$n$ word at which the length-$k$ factor is outside
the language of $Y$. In a long-run pattern any interior factor of
one run can be obtained in the relevant constant-row space, since
ending the extra permissions early just forces some zeros. Thus
only the run boundaries matter. For the single-position pattern
only the two exterior boundaries matter. Reduction adds at most
$O(kn^{4/5})$ exceptions. Integrate the uniform bound against any
invariant measure and let $n\to\infty$. Such measures give zero
mass to every cylinder outside $Y$. Consequently all invariant
probabilities are exactly those supported on $Y$, which depends
on just $\tau$ and $V$.

On a constant row choose the balanced phase with its ergodic
rotation law, periodic when the slope is rational, and use independent
fair permitted digits. Its entropy rate is $\tau$ by conditioning
on the mask, and its image lies on a line. The process is ergodic
since the independent Bernoulli shift is mixing. There is also an
ordinary unrestricted binary line in the space. It gives an ergodic
image of dimension one.

For $V>1$ choose the cycle phase of the optional row by its ergodic
rotation law and use independent fair bits. For the shift by $d$
steps this process is ergodic on a fixed cyclic position. Only
one row depends on a nontrivial phase, so the row processes are
independent. Each scalar row image, up to a fixed translation and
scale, is a system of ratio $2^{-d}$ with the $2^d$ possible sums
$\sum_i \xi^i x_i$ as digits. Finite differences of length $n$
have after multiplication by $2^{dn}$ integer coefficients of
size $O_d(2^{dn})$ in the $\xi$ basis. Different words give
different coefficients by base-$2^d$ uniqueness, so the norm
bound again gives exponential separation. The entropy is $d$ bits
per cycle on a full row and $d\sigma$ on the optional row, since
conditioning on the mask loses at most $O(\log n)$ bits over
$n$ cycles. By \cite[Theorem 1.1]{JR}, their image measures are
exact dimensional of dimensions one and $\sigma$, respectively.
The independent product has dimension $V$. Shifting the cyclic
position changes the scales and initial indices in individual
row series, preserving those dimensions and independence. Averaging
the $d$ positions gives an ergodic one-step invariant law, since
an invariant event is also invariant under a whole cycle. Its image
still has dimension $V$. Conversely every invariant law has image
dimension at most $V$ by the finite union above and the elementary
bit count for the single-position family.

\subsection{Box and intermediate dimensions}

We give bounds in bits, that is, logarithms of covering numbers at
mesh $2^{-n}$. Fix an elementary window, and denote by $w$ its
intersection length with the support. For an equal-run pattern
\eqref{eq:back} and the terminal line-segment estimate give the cost
\begin{equation}\label{eq:equalup}
             n+(\eta a/m)w+O_d(1+\sqrt n).
\end{equation}
When $n\le m-a$ this improves to $n+O_d(1)$, since every portion
ending at a run boundary has no extra bits. For increasing runs
the cost is at most $n+hw+O_d(1+\sqrt n)$, and for single-position
runs it is at most $n+vw+O_d(1)$. The number of templates and all
changes in the reduction add only $o(n)$ to the exponent. The
retained intersection ends either at the window endpoint or at
the true end of a pattern. This justifies the use of the terminal
estimate. For bounded $m$ the equal-run support has bounded length,
and for growing $m$ the limiting extra rate is at most $u$. Thus
$\du K\le1+u$.

At $n=m^3$ for successive peak values $m=2^j$, the peak supports up
to this one have length at most $dm^2=o(n)$. The later peak values
$m'\ge m^4$ have $m'-a'\ge m'/\log m'>n$ for large $m$, so none
can give a positive excess rate. Thus $\dl K\le1+l$.

Fix $0<\theta\le1$. For each large $n$ take a regular pattern with
$n^{2/3}/2<m\le n^{2/3}$, beginning at the observation origin.
Use a probability with independent fair allowed bits. At every
$t\in[\theta n,n]$ all but $O_d(m)$ positions of the prefix are
in completed readable runs. Lemma~\ref{lem:read} gives the uniform
ball bound
\[
              2^{-(1+l)t+O_d(m+n/m+1)}
\]
at radius $2^{-t}$. Similarly at $n=dm^2$ from the peak family
the bound is $2^{-(1+u)t+o(n)}$ throughout the same band. In each
case it is a single measure for the entire band. Such upper bounds
on masses imply the corresponding lower bounds on the mixed cut
costs, after an arbitrarily small decrease in the exponent.
The intermediate dimension criterion from Theorem~\ref{thm:rates}
gives $\di K\ge1+l$ and $\da K\ge1+u$. Together with the box
bounds this proves equality at every positive parameter.

\subsection{Hausdorff and packing dimensions}

The infinite increasing pattern occurs by closure. At every $t$
the number of runs met is $O_d(\sqrt t+1)$ and at most
$O_d(\sqrt t+1)$ positions are still unreadable. Indeed the last
$d$ runs and any final partial run suffice to account for them.
Independent fair allowed bits therefore give a ball bound
$2^{-(1+h)t+O_d(1+\sqrt t)}$ by Lemma~\ref{lem:read}. This proves
$\dimH K\ge1+h$.

Consider the elementary prefix class $\mathcal E$ of
Lemma~\ref{lem:reduce}. For one-sided templates in that class, pass
to a subsequence of increasingly long witnesses with the same
family of patterns. The initial idle length either tends to infinity
or is fixed on a subsequence. After any fixed idle part the observed
prefixes are factors of elementary patterns of unbounded length.
For increasing runs and single-position patterns, their entire image
families have upper box dimension at most $1+h$ by the preceding
counts applied to these prefixes. They terminate at the observation
endpoint, so no unsupported right extension is used. For the
equal-run family, $m$ must tend to infinity, so any bounded interval
after the idle prefix eventually sees at most two rows in succession,
with at most one switch. The limiting row sequence is eventually
constant. Images of all such sequences lie in a countable union of
line segments, grouping by the final row and the preceding finite
letters. This argument does not count the possible infinite masks.
It follows that the contribution from $\mathcal E$ has packing
dimension at most $1+h$.

Outside $\mathcal E$, for every $\delta>0$ there are arbitrarily
long initial words with at most $\delta n$ non-idle positions.
The union of such words at depth $n$ costs at most
$n+(d-1)\delta n+o(n)$ bits, using the template bound.
The limsup cover, then $\delta\downarrow0$, gives Hausdorff dimension
at most one for this part. This proves $\dimH K=1+h$.

For packing dimension fix a prefix witnessing exclusion from
$\mathcal E$. The same reduction at each later $n$ gives at most one
retained elementary support of length $M$ with intersection length
$w$. If $w$ is larger than the witness length, Lemma~\ref{lem:reduce}
gives $w+f(M)\le n$ and $w\le M$. Thus $w\le n/(1+\rho)$ if $p>0$,
and $w\le\sqrt n$ otherwise. In \eqref{eq:equalup} this gives an
upper rate at most $1+p$, since $u/(1+\rho)=p$ for $p>0$.
The other patterns have rates at most $1+h$. For $w$ bounded by
the witness length only a bounded extra cost occurs. Hence this
fixed class has upper box dimension at most $1+p$, and their
countable union gives $\dimP K\le1+p$.

If $p>0$, choose a subsequence of peak patterns and concatenate them
from left to right. Make each next length $M=dm^2$ so large that the
preceding constructed length $A$ satisfies $A^2=o(M)$. The least
allowed gap has $g=\rho M+o(M)$. The limiting one-sided template
occurs by compactness. Assign all permitted bits independent fair
values. At a stage end $n=A+g+M$, condition first on the preceding
$A$ bits of time. The $g$ idle binary digits in row one have spacing
$2^{-A-g}$, and every later unconditioned term together has size
$O_d(2^{-A-g})$. Thus only boundedly many gap words can contribute
to any given ball of radius $2^{-n}$. Read the peak runs as before,
omitting the final $d$ runs. The ball probability is bounded by
\[
       2^{-g-(1+u)M+o(M)}=2^{-(1+p)n+o(n)} .
\]
Every subset of positive outer measure for this law has upper box
dimension at least $1+p$. The countable-cover characterization gives
the packing lower bound. If $p=0$ the Hausdorff bound suffices.

\subsection{Higher values of the symbolic ratio}

For $\tau>d$ use the construction at symbolic ratio $d$ for the
given $V,H,P,L,U$. Take an integer $k\ge\tau$, and an integer
$D>2^k+2$. In \eqref{eq:row} use $\beta=\zeta=2^{1/(dD)}$ in
place of the old $\beta$, keeping $\xi=\zeta^D$. Add $2^k$ maps
on row one with the same ratio and with single-position digits
$\zeta^i$ for $2\le i\le2^k+1$. The coefficients of the new
powers mark each extra letter separately, while the old row and
digit markers remain independent by Eisenstein. The same integer
norm proof gives exponential separation. For any fixed bounded range
of $\tau$ this enlarged list with a common $k$ and $D$ works also
at smaller parameters by omitting unnecessary letters.

Add one elementary family consisting entirely of the new row-one
letters. Index them by $k$ bits and allow the first
$\lfloor(i+1)\tau\rfloor-\lfloor i\tau\rfloor$ bits to vary at
position $i$, fixing all others to zero. Take all lengths.
This costs $\tau n+O(1)$ symbolic bits on every length-$n$ factor
and has only linearly many masks. Geometrically an entire such
observation, including its idle exterior, is contained in a line
up to the final bounded tail. The same reduction, prefix and invariant
arguments apply, with this additional two-sided mask family included
in $Y$. It supplies an ergodic process of rate $\tau$ while keeping
all geometric bounds. In the quiet-prefix argument one may replace
$d-1$ by a fixed larger constant depending on the alphabet.

For $d=1$ and $\tau>1$ use the ordinary binary line and the new
letters in the same way, taking $\zeta=2^{1/D}$. In the independence
check the old digit one is the constant basis element and positions
not marked by any new letter are precisely the ordinary binary
positions. Allow arbitrarily long all-idle binary words and apply
the same mixing construction. All geometric dimensions and $V$
are one. This completes the proof of Theorem~\ref{thm:range}.

\section{All finite powers can miss the entropy dimension}\label{sec:packets}

We prove the first two parts of Theorem~\ref{thm:powers}.
The sets must work after taking all translates of the symbolic
patterns. A long prescribed interval with few free bits is of
little use if different coordinates can move it out of view.
We therefore organize the intervals into batches with disjoint
ranges of troublesome translations.

\subsection{Labels on factorial intervals}

Use the system \eqref{eq:row} and the increasing runs of lengths
$1,2,\ldots$, starting with row two. Define
\[
     T_j=\frac{d j!(d j!+1)}{2},\qquad
     A_r=T_{2^r},\quad B_r=T_{2^{r+1}}=A_{r+1}.
\]
These are ends of complete cycles. For large $j$ call
$[T_{j-1},T_j)$ interval $j$. We will use
\begin{equation}\label{eq:scale}
 \frac{T_{j-1}}{T_j}=O_d(j^{-2}),\qquad
          \log A_r\sim 2r2^r .
\end{equation}
Batch $r$ consists of the $2^r$ intervals $2^r<j\le2^{r+1}$.
For large $n$ let $R=R(n)$ be maximal with $B_R\le n$. Then
$R\sim l_n$, and
\begin{equation}\label{eq:earliest}
             a_n=A_{\lceil R/2\rceil}\gg (\log n)^2
\end{equation}
with the ratio tending to infinity. Indeed
$\log\log n=O(R)$ while $\log A_{\lceil R/2\rceil}/R\to\infty$.

A pattern has one label in $[N_r]$ for each batch $r$. Choose
$1\le k_r<N_r$ such that
\begin{equation}\label{eq:budget}
 \binom{N_r}{k_r}\le 2^{r-1},\qquad
            M(n)\le k_r\quad\text{if } r\le R(n)\le2r
\end{equation}
for all large $r$. Put each $k_r$-subset of $[N_r]$ on one
of the even intervals of the batch, and the empty set on all
unused intervals. Denote the assigned set by $E_j$. If the label
is in $E_j$ then the entire interval is low, meaning that only
bit $x_0$ is free on every row there. Otherwise the interval is
high and all $d$ bits are free. Take the finite initial part before
the first batch to be high. At least one of each two consecutive
intervals has empty $E_j$, also across batches.

For $M(n)=o(l_n)$ take $N_r=\lfloor r/2\rfloor$ and let $k_r$ be
the larger of $\lceil\sqrt r\rceil$ and the largest $M(n)$ in the
length range of \eqref{eq:budget}. Then $k_r=o(r)$ and
$k_r/N_r\to0$. For $M(n)=O(l_n)$ take $k_r=\lceil C_0r\rceil$
for sufficiently large fixed $C_0$ and
$N_r=k_r+\lfloor\delta r\rfloor$. For small fixed $\delta>0$
the estimate $\binom{N}{J}\le(\e N/J)^J$ with $J=N_r-k_r$
gives \eqref{eq:budget} and $\limsup k_r/N_r<1$. In both cases
$k_r\to\infty$. Finite initial choices may be omitted.

Allow every finite initial pattern cut at a cycle end, with any
labels, as an elementary pattern. Join as in Section~\ref{sec:mix}
using $f(M)=2^M$. By Lemma~\ref{lem:reduce}, each length-$n$ window
either comes from a single such pattern with idle exterior, or
has at most $2\log n$ non-idle positions. In the latter case
the same absolute bound applies to every earlier prefix of this
window. A length-$t$ elementary window has $O_d(1+\sqrt t)$ runs
and the status is constant in each run. Thus there are $2^{o(t)}$
templates at each length $t$. The same invariant-word argument
as in Section~\ref{sec:construction} proves that the invariant
probabilities are precisely those supported on the union of the
$d$ constant-row full shifts. All words on a single row occur
because there are arbitrarily long high runs in every row.

\subsection{One law and the dimensions away from zero}

Take independent uniform labels and, conditionally on these, fair
independent free digits in the infinite initial pattern. This gives
a probability on $K$ by closure. For fixed labels let $L_t$ be
the length of the low portion before $t$. At most $O_d(1+\sqrt t)$
positions fail to be readable in complete runs by time $t$.
Lemma~\ref{lem:read} gives the conditional ball bound
\begin{equation}\label{eq:lowball}
     2^{-dt+(d-1)L_t+O_d(1+\sqrt t)}
\end{equation}
at radius $C2^{-t}$, for any fixed $C$. Consequently entropy
concavity gives a lower bound after taking the mean over the labels.
Each position in batch $r$ is low with probability at most $k_r/N_r$,
so this probability law has lower information dimension at least
\begin{equation}\label{eq:info}
       d-(d-1)\limsup_r k_r/N_r .
\end{equation}
In the first case this is $d$, which also bounds the upper information
dimension. In the second it is strictly greater than one.

Given any large $n$ with $T_{j-1}< n\le T_j$, choose labels avoiding
the assigned sets in both intervals $j-1$ and $j$. This is possible
since at least one of the two sets is empty and the other is proper.
Then $L_t\le T_{j-2}=o(n)$ for all $t\le n$. This time the conditional
probability in \eqref{eq:lowball} works throughout $[\theta n,n]$
for each fixed $\theta>0$, proving both intermediate dimensions
are $d$. With any one fixed label sequence, at the ends of the odd
intervals $L_t=o(t)$. The same positive-outer-mass argument as in
the packing lower bound gives $\dimP K=d$.

\subsection{A common depth for a tuple of translated windows}

Fix $n$ and $1\le m\le M(n)$. Consider any $m$ admissible templates
of length $n$, and fix finite realizations of them. Sparse windows
in the exponential-gap alternative need no further classification.
For each other coordinate write the window as an observation
beginning at signed time $s$ in a single pattern, where negative
$s$ represents initial idle padding. The pattern may terminate
inside the observation. Extend its label sequence arbitrarily
past that point, keeping the actual exterior idle.

Use the integer batches from $\lceil R/2\rceil$ through $R$,
retaining every sixth one. Put $u_r=\lceil\sqrt{A_r}\rceil$.
For large $R$ the intervals
\[
                          (u_r,B_r^4)
\]
of the retained batches are pairwise disjoint. Indeed
$\log A_{r+6}/\log B_r\to 2^5$ by \eqref{eq:scale}.
Declare a coordinate exceptional for batch $r$ if $|s|$ is in
this interval. If $s>0$, also test the distance from $s$ to the
end of its current run in the infinite \emph{unmasked} sequence of
lengths $1,2,\ldots$. Declare the coordinate exceptional if this
distance belongs to the same interval. We may perform this test
even after termination. Each coordinate is exceptional for at
most two retained batches. By averaging there is one retained
$r$ for which only $O(m/R)$ coordinates are exceptional. We do
not require a batch avoiding all exceptions.

In this batch collect the labels of all nonexceptional single-pattern
coordinates with $|s|\le u_r$. By \eqref{eq:budget} there is an
interval $j$ whose $E_j$ contains the entire collection, by enlarging
the distinct labels to a $k_r$-set. If there are no such labels
use any assigned $k_r$-set. Use the common depth
\begin{equation}\label{eq:chosen}
                    t=T_j-u_r-1 .
\end{equation}
Then $a_n\le t\le n$ for large $n$, uniformly in these choices.
In fact $T_j/T_{j-1}\to\infty$, $T_{j-1}\ge A_r$.
At depth $t$ each nonexceptional coordinate costs at most
$t+o(t)$ bits to cover for its prescribed template, as follows.
\begin{enumerate}
\item In the sparse case there are at most $2\log n=o(t)$ non-idle
positions by \eqref{eq:earliest}. For $|s|\le u_r$ outside the
sparse case, all but at most $T_{j-1}+2u_r+1=o(t)$ positions
are in the selected low interval or the idle exterior. Count their
permitted symbols.
\item If $s\le-B_r^4$ the entire prefix is idle. If $s\ge B_r^4$,
the run containing $s$ in the unmasked sequence has length greater
than $B_r$, since a run of length $q$ ends by time $q(q+1)/2$.
The next run is at least as long. The distance to the first
boundary is either at most $u_r$ or at least $B_r^4$, so all but
the first $u_r$ positions lie in a single row. Termination can
occur only at an actual run boundary, and afterwards the exterior
is a single row. Thus either the exterior is reached by time $u_r$
or no such change interferes with the remaining long run.
Count the initial digits and cover the terminal line segment at
the final resolution.
\end{enumerate}
For every exceptional coordinate the trivial cost is $dt+O_d(1)$.
This proves the bound $mt+o(mt)$ for a tuple at its selected depth,
uniformly for $1\le m\le M(n)$.

To turn this into a cut, group the tuples assigned a given $t$ by
their \emph{length-$t$ template prefixes}. There are at most $2^{o(mt)}$
such prefixes, without any factor involving the number of length-$n$
extensions. For each prefix which arises, the preceding cost bound
uses only its allowed digits, row locations and a bounded final
tail. It therefore covers every extension of that prefix, even
if assigned a different depth. For any fixed $s'>1$ the total
$s'$-weight in \eqref{eq:Dic} is bounded by
\[
             \sum_{t\ge a_n}2^{-(s'-1-o(1))mt}=o(1).
\]
It follows that $D_{m,[a_n,n]}\le1+o(1)$ uniformly in the stated
range. The unrestricted idle line gives the reverse inequality
up to $O(1/a_n)$ by using products of its normalized length measure.
Every fixed $m$ is eventually covered by this proof since $k_r\to
\infty$, independently of whether $M(n)$ tends to infinity.
The cuts occur at depths tending to infinity, so
$\dimH K^m\le m$. The reverse follows from the contained product of
line segments. This completes the proof of Theorem~\ref{thm:powers}.

\section{Near agreement of languages}\label{sec:near}

The differences in progressive cost can be large when a fixed-length
comparison, even one retaining all the letters, is inexpensive. In this
section the two compact sets are denoted by $K_+$ and $K_-$ with
the same spatial normalization.

\begin{thm}\label{thm:near}
Fix $d\ge2$ and any function $q(n)\to\infty$. For the list
\eqref{eq:row} there are mixing subshifts $X_-\subset X_+$ with
identical invariant probabilities, $\tau=d$, $V=1$ and
\[
    \dimH K_-=\dimP K_-=1,\qquad
    \dimH K_+=\dimP K_+=d .
\]
All positive-parameter intermediate dimensions are $d$ for both.
For all large $n$ every length-$n$ word of $X_+$ can be changed
into one of $X_-$ by editing at most two intervals of total length
at most $\min(q(n),O(\log n))$. A uniformly bounded number of
letter edits, even in arbitrary positions, would force the
Hausdorff and packing dimensions to agree.
\end{thm}

\begin{proof}
Take a nondecreasing integer minorant $b(n)\to\infty$ of
$\min(q(n),\log(n+2))$ for large $n$. Choose a strictly increasing
integer function $F$ with $F(M)\ge2^M$ and
\begin{equation}\label{eq:gate}
                  b(n)\ge 8(M+1)^2\qquad(n\ge F(M)).
\end{equation}
Use $f=F$ in \eqref{eq:spacing}. In both systems keep the equal-run
patterns of length $dm^2$, $m=2^j$, with all bits free. Also use
patterns with successive run lengths $k,k+1,\ldots$ starting at
any row in the cyclic order and with all bits free. In $X_-$ allow
all initial pieces of such patterns of length at most $F(k)+k$,
including a possible partial final run. In $X_+$ also allow all
finite initial pieces starting with $k=1$ at row two, without the
length restriction. Apply the same closure and filling procedure.
The upper box and intermediate dimension lower bounds $d$ follow
from the common equal-run family. The new partial final runs require
no upper bound finer than $d$ here. The template counts and invariant
argument are unchanged since an observed window still has
$O_d(1+\sqrt n)$ run boundaries apart from negligible edits.

For $X_+$ the infinite increasing pattern gives Hausdorff dimension
$d$. For $X_-$ the elementary prefix class $\mathcal E$ contributes
packing dimension at most one. Indeed, for unbounded factor lengths
in a sequence of witnesses the starting run length of the underlying
pattern must tend to infinity, after passage to one family. The
limit after any fixed initial padding is eventually on a single
row. The remaining fixed witness classes in Lemma~\ref{lem:reduce}
have upper box dimension at most one since the retained length
there is at most $\log n$ or bounded by the witness length, with
only $o(n)$ edits. The idle line gives the lower bound.

To compare the languages, take an actual length-$n$ window in the
larger system. If at some node it first meets both children, each
child has length at most $M$ where $F(M)\le n$, taking $M$ to be
the larger length there. Erase both visible child intervals to a
fixed idle letter. This costs at most $2M\le b(n)$ and leaves an
all-idle word. If no such node occurs it suffices to consider a
single new unbounded pattern with idle exterior. Put
$k_*=\min\{k\ge1:F(k)\ge n\}$. Change the visible portion of
runs of lengths $<k_*$ to a fixed idle letter. Their total length
is at most $k_*(k_*-1)/2\le b(n)$ when $k_*>1$, by \eqref{eq:gate}
at $k_*-1$. This portion is an interval. The retained factor, if
nonempty, starts in a run of length $k\ge k_*$. From the beginning
of that run to the last retained symbol costs at most $n+k$ positions,
permitted by $F(k)+k$. If its beginning lies before the window, take
the corresponding later start in the smaller system. Otherwise
the retained factor starts at the beginning of the run, and preceding
and following idle letters can all be matched. This proves the
editing claim.

Conversely suppose at most $C$ letters need changing at every large
length. For any one-sided future in the larger space, compactness
of the smaller space gives a future differing in at most $C$
positions by taking a subsequence of the edited words. Equal
contraction ratios make the difference of their images depend
only on those positions and the old and new letters there. There
are only countably many possible translation vectors. Countable
stability of both dimensions and inclusion prove the last assertion.
\end{proof}

\subsection{What can be transferred at a fixed length?}

For an alphabet $\mathcal A$ and positive integer $k$, use a variable
$z_v$ for each word $v$ of length one through $k$. Write $c_v(w)$
for its overlapping occurrence count. For a finite language $L$
of words of length $n$, form the polynomial tensor
\begin{equation}\label{eq:word}
    T_L(z)=\sum_{w\in L}\prod_v z_v^{c_v(w)}
           e_w^{(0)}\otimes\bigotimes_{J} e_{w|J}^{(J)} .
\end{equation}
The family of position intervals $J$ may include \emph{all}
subintervals. Here $w|J$ is the word at those positions, not its
frequency. A direct sum gives each site the same summand index.
For $L_\pm=\LL_n(X_\pm)$ there is a monomial $z^D$ with
\begin{equation}\label{eq:poly}
 \deg z^D\le b(n)\sum_{j=1}^k j\,(\#\mathcal A)^j,\qquad
 z^D T_{L_+}(z)\ \preceq_{\Z[z]}\ T_{L_-}(z)^{\oplus n^{O_d(1)}} .
\end{equation}
Indeed, for each word choose an edit into $L_-$. A record of the at
most two intervals and the original and replacement letters in them
has polynomially many possibilities. Given the record, this is an
injection and the inverse on each observed subword is a fixed
relabeling. With $D_v=b(n)|v|$, the exponent
$D_v+c_v(w)-c_v(w')$ is nonnegative for a word $w$ and its edit
$w'$. At site $0$ apply the inverse on the chosen image of that
record and multiply by the monomial of these exponents. Kill all
unused labels. This proves \eqref{eq:poly} with one choice for
all variables, also over every commutative coefficient ring by
specialization. In the other direction inclusion suffices.

Additional observations of actual dyadic cells of the translations
of finite words cost at most $2^{d s}$ more copies for $s$ such
sites. Indeed, for a fixed edit record the shift of the translation
is fixed. In each coordinate the integer cell shift at a given depth
has at most two values by the floor identity. Split the record by
these choices and relabel at each site. This assertion uses finite
word translations and makes no independence assumption on carries.

For the spatial trees of the \emph{compact sets}, the prepaid cost
of making $T(\trr_{[1,n]}(K_+))$ from $T(\trr_{[1,n]}(K_-))$ is
$o(n)$ bits even when observing all depths. Indeed $K_-$ has lower
box dimension $d$, so one may first make the full cube and then
delete unneeded leaves at $0$. The progressive infimum is exactly
$d-1$. The upper bound follows by making the cube progressively.
For the lower bound follow the proposed full-prefix restriction
by making the cube from $K_+$ at any positive rate, possible by
$\dimH K_+=d$. Two registers can be combined by interleaving their
new bits at each step. Theorem~\ref{thm:rates} forces the total
rate to be at least $d-1$. This composition is for full-prefix
targets, without any auxiliary line.

\section{Scope of the conclusions}

The price calculation is exact at fixed depth and in the limit of
large tensor powers. The mixed-depth estimates quantify a different
operation, namely imposing a single extraction on a finite power
at a growing number of depths. Even one measure with maximal information
dimension need not produce a finite power reaching that rate at all
depths. For the sub-self-similar sets above the rare low intervals
are invisible to averages at any one large depth, while a cover of
each finite power can select one of them jointly. The short changes
in Theorem~\ref{thm:near} give a second obstruction to recovering
progressive rates from fixed-length data.

The constructions use scalar linear parts and the input from the
line in Section~\ref{sec:necessity}. We do not infer the same
range for arbitrary rotation groups. The endpoint statement of
Theorem~\ref{thm:rates} concerns extraction of new symbols.
Proposition~\ref{prop:full-obstruction} prevents a direct replacement
by the unassisted full-prefix target in the finite cut theorem.
Theorem~\ref{thm:critical} gives the corresponding geometric failure
even with a growing allowance. For new symbols the infinite-field
argument removes the auxiliary line. We leave open whether the same
can always be done over the integers.

\paragraph{Proof materials.}
The \href{https://github.com/AxelHu/lean-formalizations/tree/d47935f092fe1c428fa68c4fd043a8ba871afb63/prefix-dimensions}{Lean proofs and reproduction guide} include the finite routing construction,
the full-prefix obstruction over arbitrary fields, and selected
symbolic estimates. The concentration bounds, geometric realizations
and limiting dimension arguments are proved in the text.

\end{document}